\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdfauthor={Kunal Tyagi},pdftitle={Deterministic summaries for exclusion queries},
pdfsubject={Deterministic streaming memory for every prefix and every exclusion query}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\ind}{\mathbf 1}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\aside}[1]{\par\smallskip\parbox{.97\linewidth}{\footnotesize\color{graytext}#1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb R}
\newcommand{\emptyflag}{\textnormal{\textsc{empty}}}

\begin{document}\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Deterministic summaries for exclusion queries\par}
\vspace{.44em}
{\large Streaming, arbitrary merges and sparse inhibitory attention\par}
\vspace{.55em}
Kunal Tyagi\quad {\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
{\small 1 January 2027}
\end{center}

\begin{abstract}
An exclusion query asks for the mass and mean of all rows carrying none of a specified set of tags. Even a tiny surviving fraction must be estimated accurately. With at most $p$ tags on each row and $q$ in the query, we give deterministic summaries using $O_{p,q}(D/\eps)$ numerical counters for values in $[-1,1]^D$. They recognize empty answers exactly and handle all prefixes, adaptive queries and arbitrary attenuation. We isolate the assumptions under which additive summaries yield relative error, both sequentially and through arbitrary binary merges. An extension to continuous keys keeps inverse-first-power accuracy dependence with polynomial cost in the logit bound at fixed sparsities. These summaries can be large. On a million ratings, a simple table of marginal sums gives better worst-case accuracy than the tested pooled counters.
\end{abstract}

\section{A small denominator can change the answer}

Suppose that almost every event in a log has either tag $a$ or tag $b$. The events carrying neither tag may all have the opposite value from the rest of the log. Even an accurate summary of the unconditional mean may say very little about their conditional mean. The learner must be prepared for the choice of tags to arrive \emph{after} the stream.

For each item $i$, let $S_i$ be its set of at most $p$ tags, $w_i>0$ its weight and $v_i\in[-1,1]^D$ its value. A query supplies $Q$ with $|Q|\le q$ and a factor $a_j\in[0,1]$ for each $j\in Q$. At prefix $t$ we seek
\begin{equation}\label{e:attention}
 M=\sum_{i\le t}w_i\prod_{j\in Q\cap S_i}a_j,\qquad
 y=M^{-1}\sum_{i\le t} w_i v_i\prod_{j\in Q\cap S_i}a_j .
\end{equation}
Return \emptyflag{} when $M=0$. With positive factors this is softmax over binary sparse keys, log priors $\log w_i$ and nonpositive query coordinates $\log a_j$. Setting a factor to zero gives a hard exclusion. A tag absent from the query has factor one.

\smallhead{Main idea.}
Group items by the smallest surviving mass of a query that can still see them. A block moves to a larger scale only when every query that sees it has enough mass to tolerate the move. Two ordered set arguments control all past error and the number of simultaneously occupied scales. A second algorithm instead pairs equal portions of mass from blocks visible to different sets of queries. This keeps relative error under control even if summaries are merged in arbitrary order.

\smallhead{Which property of the tests matters?}
Theorem~\ref{t:general} separates the length of a chain of visible test sets from the additive estimator inside each block. The sequential version uses $2B$ blocks for $B=\binom{p+q}{p}$. The unrestricted merge version imposes an extra scaling condition. Neither requires a probability distribution on the stream or the queries.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Method & Guarantee or access & Main dependence at fixed sparsity\\
\midrule
Representative weights \cite{lsz}&Static, simultaneous& $\eps^{-2}U^{o(1)}$ support\\
Universal subsets \cite{bky}&Stream, fixed test& $(\eps^{-2}+\log\log n)\log n$ words\\
Chain contraction \cite{bgp}&Static, simultaneous& $\eps^{-2}$ up to logarithms\\
This work &Every state and test& $D/\eps$ numerical counters\\
\bottomrule
\end{tabular}
\end{center}
Here $U$ counts tags and $n$ counts item types. Output formats, precision and success conventions differ. Sections 2 and 7 give the conditions.

\smallhead{Empirical limits.}
With 5,904 bytes of persistent payload, far below the sufficient bound, the sequential algorithm recovered every scheduled answer on a synthetic two-tag stream where less than $4\times10^{-12}$ of the prior mass remained at the last probe. A simpler frequency counter performed better on a broad-support control and on the primary trained prediction task at 1,800 bytes.

\section{Guarantee and scope}

Let $p,q,D$ be positive integers and $0<\eps\le1$. Define
\[
 B=\binom{p+q}{p},\quad
 P=\sum_{h=1}^{\min(p,q)}\binom ph,\quad
 A=\sum_{h=1}^{\min(p,q)}\binom qh,\quad
 K=\left\lceil\frac{64BPA}{\eps}\right\rceil.
\]
\begin{theorem}\label{th:main}
There is a deterministic insertion-only algorithm for \eqref{e:attention}. At every prefix, simultaneously for all queries, it recognizes \emptyflag{} exactly and satisfies
\[
 |\widehat M-M|\le (\eps/5) M,\qquad
 \|\widehat y-y\|_\infty\le\eps\quad(M>0).
\]
It stores at most $2B$ blocks. Each has a scale index, at most $B$ representative supports, $D+1$ totals and $D+1$ dictionaries with at most $K$ counters each. A dictionary key is a subset of at most $\min(p,q)$ tags. The inputs and queries may depend on all preceding outputs.
\end{theorem}

\smallhead{Resources.}
For fixed sparsities this is $O_{p,q}(D/\eps)$ numerical counters. With tag universe size $U$, positive integer weights at most $W$ and shifted values $(1+v_{ij})/2$ on a $2^{-b}$ grid, each counter takes $O(b+\log(1+tW))$ bits. A tag takes $\lceil\log_2(U+1)\rceil$ bits. A common denominator for weights can be cleared. The scale index for integer weights can be stored in $O(\log(2+tW))$ bits. The result counts persistent state. Exact arithmetic on arbitrary real inputs or evaluating a soft query of arbitrary precision requires separate accounting. Neither the constants in $p,q$ nor enumeration time are small in general.

\smallhead{Representative counters.}
Lokshtanov, Saurabh and Zehavi \cite{lsz} already ask for a simultaneous multiplicative estimate of the mass disjoint from each query. Their representative counters have randomized support bound $B\,2^{o(p+q)}\eps^{-2}U^{o(1)}$ in the setting of their Section 1.1. A nonnegative counter can be applied separately to shifted value channels. Our target is a deterministic state maintained online with inverse-first-power precision dependence. We give up their dependence on sparsity and their form of output. Our dictionaries store overlapping subset counts. They need not describe a positively reweighted subset of the input.

\smallhead{Other ways to measure the problem.}
For the incidence matrix of masks versus items, an entry is one if the item survives. The heavy-hitter dimension is the largest order of a permutation submatrix \cite{bky}. The chain length is the largest order of a triangular submatrix with ones on the diagonal, up to row and column order \cite{bg,bgp}. Both are at most $B$ by Lemma~\ref{l:skew}, and both can equal $B$ by taking all $p$-sets of $p+q$ tags and their complementary masks. Section~\ref{s:cost} compares the resulting bounds.

\smallhead{Sequence models.}
Structured recurrent layers exploit algebraic structure in their transitions \cite{ssd}. BalanceKV and subsequent work study general softmax cache approximations and space bounds under their respective error metrics and norm assumptions \cite{balance,tight}. Here the query norm is unbounded in the inhibitory direction. The keys and their interaction with the query are much more restricted. The algorithm uses discrete dictionaries and conditional operations. The earlier prediction test used learned features with a fixed readout. Our timings measure summary operations. They exclude model training and inference.

\section{From sunflowers to ordered witnesses}

The sparse-alphabet construction in OpenAI's sunflower paper \cite{sunflower} suggested asking when the identities of many symbols can be suppressed without introducing large false agreements. There is a direct reduction with a serious precision cost.

\smallhead{A first construction.}
Suppose $r>q$ distinct supports share the same pairwise intersection $C$. Their petals outside $C$ are disjoint. Subtract the smallest of their weights, $u$, from every row and insert a row of weight $ru$ at $C$ carrying the mean of their values. Equal supports can always be combined by taking a weighted mean. A hard exclusion meeting $C$ sees none of this change. Otherwise it hits at most $q$ petals and at least $(r-q)u$ of the touched weight had survived. In every nonnegative channel bounded by unit mass, the added mass from suppressed items is at most $qu$.

To see how the cost compounds, merge only equal-cardinality supports, so each new representative falls to a strictly smaller cardinality. For a fixed mask, at each cardinality the total surviving mass can grow by at most a factor $1+q/(r-q)$. Indeed each portion of mass visits that cardinality at most once. Processing all operations in decreasing cardinality for this accounting gives growth at most $(1+q/(r-q))^p$. The same absolute increase bounds the error in any shifted channel. Taking $r$ of order $pq/\eps$ suffices. But even all transversals of $p$ disjoint sets of $r-1$ tags have no such sunflower of size $r$. Even an exponential-in-$p$ sunflower threshold with $\log B_r=O((\log r)^4(\log\log(2r))^{5/2})$ \cite{sunflower} gives an upper estimate $B_r^p$ with its base depending on $1/\eps$. Independently of how tight that upper estimate is, this rule alone may keep $(r-1)^p$ supports. We therefore work with a weaker pattern that connects different times in the stream.

\begin{lemma}[Skew two-families inequality]\label{l:skew}
Let $|S_i|\le p$, $|F_i|\le q$, $S_i\cap F_i=\varnothing$ and $S_i\cap F_j\ne\varnothing$ for $i<j$. There are at most $B$ pairs.
\end{lemma}
\begin{proof}
Pad to sizes $p,q$ with fresh private tags. Assign distinct Vandermonde columns of length $p+q$ to all tags. Wedge the columns in each $S_i$ and pair with the wedge for each $F_j$ by taking the determinant of the concatenated columns. The matrix is triangular with nonzero diagonal and has rank at most $\dim\bigwedge^p\R^{p+q}=B$.
\end{proof}

\smallhead{Representatives.}
We use this classical inequality in the spirit of representative families \cite{rep}. For a hard mask $F$, a row survives if $F\cap S_i=\varnothing$. Scan the supports of a block. Retain a support if it survives some legal mask under which no earlier retained support survives. Take one such mask as witness. Lemma~\ref{l:skew} limits the list to $B$ supports. It tells exactly whether the block has a survivor for any mask. To combine blocks, apply the same procedure to the union of their lists. We require only existence, so tags in neither the candidate nor the current list need never be tried.

\section{The update rule}

We first solve all hard queries $F$, with $|F|\le q$. Write $W_F(t)$ for their true surviving weight. Use channels $u_i=(1,(1+v_i)/2)$, so all entries are in $[0,1]$. A block is a conceptual set of rows. Its stored representation consists of the following summaries.

\smallhead{The channel counters.}
Store each total $\sum_i w_i u_{ic}$ exactly within the block. In channel $c$, each row also contributes $w_i u_{ic}$ to the counter for every nonempty $R\subseteq S_i$ with $|R|\le q$. There are at most $P$ contributions. Add like counters when combining blocks. When a dictionary has more than $K$ positive counters, take $K+1$ distinct positive entries, subtract their minimum from all $K+1$ and remove zeros. Repeat if necessary. Fix all traversal and tie orders. This is a mergeable frequent-item operation \cite{merge}. A cancellation of size $z$ consumes $(K+1)z$ of counter mass and changes any single count by at most $z$.

\smallhead{Reading a block.}
Use its representative list from Section 3. If no row survives $F$, report zero in every channel. Otherwise return
\begin{equation}\label{e:incl}
  \text{total}_c+
  \sum_{\substack{\varnothing\ne R\subseteq F\\ |R|\le p}}(-1)^{|R|}\,\widehat C_c(R).
\end{equation}
Missing entries are zero. Without cancellations this is exact by inclusion-exclusion. At most $A$ counter entries occur in the sum. The initial existence test is essential. Even a tiny relative error in a huge block must not contribute when the entire block is excluded.

\smallhead{Moving blocks.}
Begin with no blocks. For insertion $(S,w,v)$, form a single snapshot of the hard denominator estimates after adding the exact new row:
\[
 L_F=\widehat W_F^{\rm old}+w\ind\{S\cap F=\varnothing\}.
\]
The first term sums the old blocks' estimates from \eqref{e:incl}. For each old block $G$ and the new singleton, define
\[
 h_G=\left\lfloor\log_2\min\{L_F: |F|\le q,\ \text{some row of }G\text{ survives }F\}\right\rfloor .
\]
The empty mask is eligible. The next section proves that the minimum is positive. Assign the singleton to level $h_G$. Move an old block at level $l$ to $\max(l,h_G)$. Combine blocks with the same destination, merging representatives and channel counters there. All decisions use the same snapshot. There are no intermediate moves through skipped levels.

\smallhead{Finite search.}
Enumerate masks on the union of stored representatives' tags, counter keys and the incoming support. Removing all other tags changes neither $L_F$ nor eligibility. This takes at most $\sum_{j=0}^q\binom{m}{j}$ masks for $m$ distinct stored and incoming tags. Masks can be tried one at a time. No table indexed by the full tag universe is required. A hard read uses only the queried subsets and the representative lists.

\section{Why the errors stay bounded}\label{s:charge}

\begin{lemma}[Charging past insertions]\label{l:time}
Mark any insertions $i$ having a witness $F_i$ disjoint from $S_i$ with $W_{F_i}(i)\le H$ just after insertion. The total marked weight in any prefix is at most $BH$.
\end{lemma}
\begin{proof}
Take the last remaining marked insertion. Remove it together with all remaining marked rows disjoint from its witness. Each step removes weight at most $H$ because all removed rows had already arrived at the witness time. An earlier selected support intersects every later selected witness. Lemma~\ref{l:skew} permits at most $B$ steps.
\end{proof}

\begin{proof}[Hard-mask part of Theorem~\ref{th:main}]
Take $\delta=\eps/5$. Induct on prefixes, requiring in each hard channel an absolute error at most $\delta W_F$, with the empty prefix exact. After the next insertion the snapshot satisfies
\[
 (1-\delta)W_F\le L_F\le(1+\delta)W_F
\]
for the new true mass. Every mask seeing a row of a resulting level-$l$ block has $W_F\ge 2^l/(1+\delta)$. This follows from its assignment if the level is new or increased. For an old block staying in place, it follows by induction from monotonicity of surviving mass. Every occupied level also has a witness with
$W_F<2^{l+1}/(1-\delta)$, by the minimum defining $h_G$ and $l\ge h_G$.

Order the occupied levels by parity. The ratio of the sum of earlier witness masses in the same parity class to the current witness mass is strictly below
\[
 \frac{2(1+\delta)}{1-\delta}\sum_{j\ge1}4^{-j}
 =\frac{2(1+\delta)}{3(1-\delta)}\le1 .
\]
The geometric sum used by any finite prefix is strictly smaller even at $\delta=1/5$. Some row surviving it must meet all earlier witnesses. Reverse this list of pairs and apply Lemma~\ref{l:skew}. Thus at most $2B$ levels are occupied.

Over the entire history, rows \emph{starting} at level $l$ have total weight at most $2B2^l/(1-\delta)$ by Lemma~\ref{l:time} applied at insertion. Sum over all starting levels no larger than $l$. The total original weight ever visiting $l$ is at most $4B2^l/(1-\delta)$. No row returns after leaving a level. Consequently cancellations charged to level $l$ in one channel have total size at most $4PB2^l/((1-\delta)(K+1))$.

A cancellation affects only one descendant block. When that block has no surviving row, the existence test makes its reading exact. Otherwise its current level is at least $l$, so $2^l\le(1+\delta)W_F$. This accounting includes past errors that an earlier read may have hidden. Summing over all possible levels and the at most $A$ terms gives error at most
\[
 \frac{4PBA}{(1-\delta)(K+1)}
 \sum_{2^l\le(1+\delta)W_F}2^l
 \ \le\ \frac{8(1+\delta)PBA}{(1-\delta)(K+1)}W_F
 \ \le\ \delta W_F .
\]
This closes the induction for every hard mask.
\end{proof}

\smallhead{Faster scale selection.}
A variant adds one coarse denominator dictionary of capacity $64BPA$ per block. Use only this channel and the shared representatives for scale decisions. The preceding argument applies with $\delta_0=1/5$ to the coarse estimate. All location and charging bounds hold with $\delta_0$. Hence the fine channels still incur error at most $12PBAW_F/(K+1)\le\eps W_F/5$. The mask search now depends only on $p,q$. Merge sorted lists of keys. When needed, select the $(K+1)$st largest count $c$ in linear time and subtract $c$ from all entries, flooring at zero. This consumes at least $(K+1)c$ and loses at most $c$ per key, as required. For fixed sparsities the variant takes $O_{p,q}(D/\eps)$ worst-case operations per insertion, assuming unit-cost word arithmetic, comparisons and bit-length extraction. The timing test below uses a different search rule.

\subsection{Searching by marginal mass loss}\label{s:search}

The hidden constant in a coarse exhaustive search can dominate every other cost. Here are the parameters of the original coarse variant. The last column instead bounds the number of visited nodes of the branching algorithm below.
\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$(p,q)$ & $B$ & $P$ & $A$ & $2B$ & $K_0=64BPA$ & $\sum_{i=0}^q(7pq)^i$\\
\midrule
$(1,1)$&2&1&1&4&128&8\\
$(1,2)$&3&1&2&6&384&211\\
$(2,2)$&6&3&3&12&3,456&813\\
$(2,3)$&10&3&6&20&11,520&75,895\\
$(3,3)$&20&7&7&40&62,720&254,080\\
\bottomrule
\end{tabular}
\end{center}

For $p=q=2$, the $2B$ denominator dictionaries alone can name up to $82{,}944$ tag positions. Representatives and the incoming row add at most 146 more. Exhaustive enumeration on this upper bound would allow over three billion pairs. These counts are ceilings, not observed runtimes.

\smallhead{Branching variant.}
Give the independent coarse channel capacity $K_* = 2048qBPA$. Use its estimate $L$ in the snapshot and visit the empty mask. From a visited $F$ with $L_F>0$ and $|F|<q$ visit $F\cup\{x\}$ for each $x\notin F$ with
\[
                   L_F-L_{F\cup\{x\}}\ \ge\ L_F/(6q).
\]
Use the smallest eligible estimate encountered for each block. All destinations still use the same snapshot.

\smallhead{Proof.}
Induct on the stream, requiring coarse error at most $\delta_*=1/(128q)$ relative to hard surviving mass. The snapshot inherits this accuracy. If a minimizing true mask $F^*$ for a block contains a visited $F$ and $W_{F^*}\le4W_F/5$, some added tag covers at least $W_F/(5q)$ of the survivors. Its estimated drop exceeds $L_F/(6q)$ since
$1/5-1/64>(1+1/128)/6$. Thus a branch remains inside $F^*$, maintaining visibility of that block. Eventually a visited node has mass at most $5W_{F^*}/4$. Conversely every selected tag covers at least $W_F/(7q)$ by
$(1-1/128)/6-1/64>1/7$. Summed coverage is at most $pW_F$. This proves the branching bound, counting repeated masks along distinct paths.

For a level $l$ the lower location bound becomes $W_F\ge 2^l/[(5/4)(1+\delta_*)]$. The upper witness bound stays $W_F<2^{l+1}/(1-\delta_*)$ because the chosen estimate is attained. The modulo-two argument works since
$2(5/4)(1+\delta_*)/[3(1-\delta_*)]<1$. The charging proof changes its final factor to $8(5/4)(1+\delta_*)/(1-\delta_*)<11$. Thus coarse relative error is at most $11BPA/(K_*+1)<\delta_*$, closing the induction. The fine capacity in Theorem~\ref{th:main} still suffices. This avoids treating the unknown $W_F$ as an available quantity.

\smallhead{Enumeration cost.}
At each internal node scan the representatives, coarse keys and incoming row. For a visible block, the change in \eqref{e:incl} comes from keys $R$ with $R\setminus F=\{x\}$. Accumulate their signed drops by tag. For a tag common to all currently surviving representatives, replace that block's drop by its entire current estimate, since the child is invisible. Add the incoming row's exact drop. Tags never named have zero drop. This is one scan with a temporary associative array and set intersections. The node bound excludes this work and the cost of finding representatives. Even at $p=q=2$ the larger coarse capacity is 221,184 counters per block.

\begin{quote}\small\itshape
SequentialUpdate(row)\\
\quad Freeze current blocks and the new singleton.\\
\quad BranchAndBoundScale(empty set)\\
\quad Mark all destinations using the recorded minima.\\
\quad Coalesce at each destination and reduce witnesses.\\[2pt]
BranchAndBoundScale(F)\\
\quad Update each visible block's minimum with L(F).\\
\quad Stop at depth q or at zero mass.\\
\quad Accumulate all marginal drops in one scan.\\
\quad Recurse on each extension passing the drop test.
\end{quote}

\smallhead{Pooling live slots.}
For $n$ occupied levels, a budget of $2BK$ slots per fine channel permits capacity $\lfloor 2BK/n\rfloor$ at each level. At a decrease prune each affected dictionary once by subtracting its first discarded count and clipping at zero. Every positive decrement still consumes at least $K+1$ entries. Charge the decrement at the current level before moving, or at the destination after combining. A larger capacity cannot restore past cancellations. Exact representatives and the dedicated coarse channel are unchanged. This variant preserves accuracy with extra reallocation work. The amortized bound of Section~\ref{s:cost} uses a fixed guaranteed capacity, with nodes allocated only as needed.

\section{Soft queries, precision and key amplitudes}

\smallhead{Completion of the proof.}
For a soft query, draw a hypothetical mask $F\subseteq Q$ by excluding each tag $j$ independently with probability $1-a_j$. A row survives with probability $\prod_{j\in Q\cap S_i}a_j$. Evaluate the finite expectation over at most $2^q$ masks exactly, averaging the \emph{unnormalized} hard channel estimates before division. Each averaged channel has absolute error at most $\delta M$ by linearity. This also proves exact recognition of zero mass. For any true shifted channel mass $Z\in[0,M]$, the corresponding output satisfies
\[
 \left|2\frac{\widehat Z}{\widehat M}-1-
       \left(2\frac{Z}{M}-1\right)\right|
 \le \frac{4\delta}{1-\delta}\le\eps\qquad(M>0).
\]
Clipping the result to $[-1,1]$ is harmless. The proof works for any explicitly supplied mixture of legal hard masks. The expectation is a formula for the decoder and requires no actual sampling.

\smallhead{Avoiding unnecessary masks.}
If the block has a survivor for the entire query $Q$, its existence test succeeds for every subset. A stored term with key $R\subseteq Q$ in \eqref{e:incl} gets coefficient $\prod_{j\in R}(a_j-1)$ by independence. Read at most $A$ nonempty keys instead of enumerating masks. With partial visibility condition on bans only in $Q$ intersected with the union of representative supports. Given these bans, visibility is fixed. For a visible outcome use coefficient $-1$ on each banned internal tag, zero on each unbanned internal tag, and $a_j-1$ on each external tag, multiplying within $R$. Average the unnormalized contributions. Ignoring the external tags entirely would lose their counter effects. For a common core a single scan suffices, as shown in Section~\ref{s:coremerge}.

\smallhead{Finite amplitudes.}
If each tag instead takes one of $L$ fixed positive amplitude levels, encode rank $l$ by its first $l$ threshold tags. For a queried coordinate prescribe penalties $1=a_0\ge a_1\ge\cdots\ge a_L\ge0$. Choose threshold $j$ with probability $a_{j-1}-a_j$, or none with probability $a_L$. Rank $l$ survives with probability $a_l$. Independently combine these choices across coordinates. Theorem~\ref{th:main} applies with $pL$ in place of $p$ and the same $q$. Enumeration can cost $(L+1)^q$ masks. This extension trades a quantization constraint for larger state.

\begin{proposition}\label{p:lower}
Let $0<\eps\le1/8$, $r=\lfloor1/(4\eps)\rfloor$ and $B'=\binom{p+q-2}{p-1}$. With $p+q-2$ public tags and $U_0\ge r$ extra tags, a deterministic summary for all queries requires at least
\[
 B'\left(rD+\log_2\binom{U_0}{r}\right)
\]
bits on some stream of $2rB'$ rows, even with unit weights and sign values.
\end{proposition}
\begin{proof}
For each $(p-1)$-set $C$ of public tags choose $r$ distinct extra tags. For each chosen $u$ pick $v_{C,u}\in\{-1,1\}^D$ and insert $(C\cup\{u\},v_{C,u})$ and $(C,-v_{C,u})$. Exclude the public complement of $C$ together with one extra tag. Only group $C$ survives. Its mean is zero if the tag is absent and $-v_{C,u}/(2r-1)$ otherwise. The magnitude exceeds $2\eps$. All choices are recoverable from accurate answers, proving the bound by counting.
\end{proof}

With $p,q,D$ fixed and $U_0\ge r^2$, this gives order $1/\eps$ words of $O(\log U_0)$ bits, matching the upper bound on these lengths and precisions. It leaves the full dependence on $p,q,D$ and the dynamic range open.

\smallhead{Spending several exclusions on the extra tags.}
For $0<\eps\le1/64$ and any $1\le s\le q$, put
$u=\lfloor s/(4\eps)\rfloor$ and $G_s=\binom{p+q-1-s}{p-1}$. We obtain
\[
 \Omega(G_s sD/\eps)\quad\text{bits on }2uG_s\text{ unit-weight rows}
\]
using $p+q-1-s$ public and $u$ extra tags. Use the preceding paired rows with every extra tag in every group $C$. Independently in each group and value coordinate choose a binary sign word of length $u$ and minimum distance $2s$. Greedy deletion gives a code of size at least $2^{u(1-H_2(2s/u))}$ by the Hamming ball bound. Here $H_2$ is binary entropy and $2s/u\le1/8$.

For two different words some $s$ positions differ in a common direction. Exclude those tags and the public complement of $C$. Only this group remains. Its relevant coordinate is minus the sum of those $s$ signs divided by $2u-s$. Thus the gap $2s/(2u-s)>s/u\ge4\eps$ separates the states. Fixing a random tape under the uniform prior gives the same asymptotic bound for simultaneous success probability at least $2/3$.

Take $s=\lceil q/p\rceil$. If $q\le p$ then $s=1$ and $G_1/B=pq/[(p+q)(p+q-1)]$. If $p=1$ then $s=q$ and $G_s=1$. In the remaining case
\[
 \log(G_1/G_s)=\sum_{i=1}^{s-1}\log\left(1+\frac{p-1}{q-i}\right)
 \le\frac{(s-1)(p-1)}{q-s+1}\le1.
\]
These cases give $\Omega((q/(p+q))BD/\eps)$ bits, including $\Omega(qD/\eps)$ for singleton supports. This is a bit bound. Dividing by the per-word precision is necessary before comparing it with a counter count.

\section{Insertion cost and related bounds}\label{s:cost}

\begin{corollary}
For fixed $p,q$, the guarantee of Theorem~\ref{th:main} admits deterministic $O_{p,q}(D\log(2/\eps))$ amortized insertion time and the same worst-case query time, with $O_{p,q}(D/\eps)$ words of state under the arithmetic assumptions of Section 5. Query precision is charged separately.
\end{corollary}
\begin{proof}
Use the additional coarse denominator in Section 5. Scale decisions therefore cost $O_{p,q}(1)$. Order blocks by earliest insertion, independently of level. At a collision keep the oldest block's dictionaries. Replay the other positive counts as weighted updates to them in a fixed order \cite[\S3.2]{med}. Relabel a moving block without a collision in place. A list of at most $2B+1$ names suffices. Interleaving replays and $K+1$-way cancellations is valid since every cancellation consumes the same mass as before and is charged at its destination.

For one fine channel, label each positive singleton counter by a fresh token. There are at most $P$ per arrival. Replaying into an absent key moves the token. Combining with an existing key retires the source token. Removing a key retires its token. At birth, a token has at most $2B$ older blocks. Each replay takes it to a strictly older block, even on its last replay. Those names were all alive at its birth, since names are never reused and only younger blocks are born. Thus at most $(2B+1)Pt$ creations and replays occur in $t$ insertions. This bound uses the insertion order.

Store each dictionary in balanced trees ordered by key and by (raw count, key). The actual count is the raw count minus a common offset, initially zero. On overflow raise the offset to the minimum raw count and delete all ties. This implements the cancellation exactly. The offset increases by at most $PtW/(K+1)$ in total for one dictionary on integer streams. Each tree operation costs $O(\log(2K))$. Charge deleting a key or reclaiming a source node to its creation or transfer. Allocate nodes as needed. Each query reads at most $2^q$ masks, inspecting at most $A$ keys per channel and block. These bounds give the claim.
\end{proof}

\begin{quote}\small\itshape
AmortizedBSTReplay(source, oldest destination)\\
\quad For each key replay raw count minus source offset.\\
\quad Update the key tree and the raw-count tree.\\
\quad On overflow move the offset to the minimum raw count.\\
\quad Delete all tied minima from both trees.\\
\quad Release source nodes after transfer.
\end{quote}

\smallhead{Universal subset sums.}
For $n$ possible item types, a hard denominator is a subset $\ell_1$ norm of the frequency vector. Braverman, Krauthgamer and Yang \cite[Theorem 2.22]{bky} give a one-pass randomized estimate in $O(B(\eps^{-2}+\log\log n)\log n)$ words for polynomial-length insertion streams, with success probability at least $0.9$ per fixed query. They also discuss amplification to all sets. Their set systems are much more general.

\smallhead{Weighted sparsification.}
Building on \cite{bg}, Brakensiek, Guruswami and Putterman \cite[Theorem 4.8]{bgp} already give a static positive reweighted subset preserving all these masses with $O(B\log^2(B/\eps)(\log\log(B/\eps))^2/\eps^2)$ entries, with logarithms bounded below by one. This is independent of the universe. Both prior results can be applied separately to shifted channels. Our contribution concerns deterministic online updates and the inverse-first-power dependence on precision for overlapping masks.

\smallhead{A height-dependent comparison.}
A relative static reducer, for example the existence bound in \cite{bgp} implemented by searching for feasible weights, gives a different comparison. On a tree of known height $h\ge1$ use accuracy $\gamma=\eps/(20h)$ at each reduction. Nonnegative weighted sums preserve the worst multiplicative interval of the children. Induction gives factors between $(1-\gamma)^h$ and $(1+\gamma)^h$, within $\eps/5$ of one. Zero stays zero. Thus the per-channel support bound at one node scales as $B h^2/\eps^2$ up to logarithms, before accounting for weights or working memory. A balanced tree has logarithmic height. Maintaining a frontier of such nodes costs extra space. A randomized implementation needs simultaneous success, for example by a union bound with a failure budget per node. This comparison does not give the same bound on arbitrary-height trees.

\section{A second construction for arbitrary merge trees}\label{s:merge}

The chronological argument in Sections~\ref{s:charge} and~\ref{s:cost} requires an insertion order. In a distributed computation, two processors may have summarized separate histories before meeting. Summing their answers works for a given query but leaves two states. Repeating that strategy lets memory grow with the number of processors. We give a different algorithm that closes under arbitrary binary merges. The first version uses the chain length directly. Section~\ref{s:coremerge} replaces the large capacity per dictionary by grouping rows by their common tags.

\begin{theorem}[Fully mergeable state]\label{t:tree}
Under the model of Theorem~\ref{th:main}, there is a deterministic summary with the same error bounds at every node of any binary merge tree. Each node stores at most $B$ blocks, each with at most $B$ representatives and $D+1$ totals and dictionaries. A sufficient capacity per dictionary is
\[
 J=\left\lceil 6\cdot 2^{B-1} A P/\eps\right\rceil .
\]
For integer weights and the grid assumption in Section 2, each numerical field uses $O_{p,q}(b+\log(2+tW/\eps))$ bits, where $t$ counts the leaves below the node. No final horizon is needed.
\end{theorem}

Here a leaf is one item. Every node accounts for the multiset of its leaves, including repetitions. Different merge orders need not yield identical states. The exponential dependence on $B$ makes this a structural result. Section 4 gives a better sparsity dependence for sequential use.

\smallhead{Signatures and levels.}
For a block $G$ with positive total prior mass $w(G)$ let $\sigma(G)$ be the set of hard masks seeing at least one of its rows. It is represented by at most $B$ supports by Section 3. A union of blocks takes the union of signatures. To decide inclusion between signatures it suffices to enumerate masks on tags in the two representative lists. Deleting other tags does not change either answer.

A strictly increasing chain of nonempty signatures of length $l$ has $l\le B$. For each step choose a mask in the new signature outside the preceding one, starting from the empty signature, and a support in the new family surviving that mask. Every earlier chosen support is hit by every later mask. Apply Lemma~\ref{l:skew}. We allow arbitrary finite families of supports in this argument.

Give each block a level $j\ge1$ certifying that some such chain of length at least $j$ ends at its signature. Only the integer need be stored. We also maintain
\begin{equation}\label{e:balance}
 W_F(G)\ge 2^{1-j}w(G)\quad\text{for every }F\in\sigma(G),
\end{equation}
where $W_F(G)$ is the true surviving mass of the conceptual rows in that block. A singleton starts at level one. This balance makes a uniform additive approximation inside each block sufficient for a relative estimate after summation.

\subsection{The merge rule and the error budget}

Take the block lists of both children. While two blocks $G,H$ share a level $j$, use the following rules, with a fixed tie order.

\begin{enumerate}
\item For identical signatures merge the entire blocks at level $j$.
\item For strict containment raise the block with the larger signature to $j+1$ unchanged. Leave the smaller at $j$.
\item For incomparable signatures set $m=\min(w(G),w(H))$. Take a fraction $m/w(G)$ of \emph{every} row of $G$ and a fraction $m/w(H)$ of every row of $H$. Unite these portions of equal mass at level $j+1$. Leave the single excess portion, if any, at level $j$.
\end{enumerate}

A positive fraction has its parent's signature. In the second case a chain for the smaller signature extends by one. In the third, a chain for either signature extends to their union. The new block has weight $2m$, and any mask seeing it sees at least $2^{1-j}m$ in one portion. Thus both invariants hold. The first case works by addition. The integer potential $\sum_G(B+1-j_G)$ starts at most $2B^2$ and drops by at least one per operation. There is at most one final block per level. This establishes termination even with arbitrary positive real weights.

\begin{quote}\small\itshape
MergeAndRound(left, right)\\
\quad Unite child lists and select the grid for their leaf count.\\
\quad While a level repeats, take the first colliding pair.\\
\quad Equal signatures combine, nested ones raise the larger.\\
\quad Otherwise transfer equal masses to the next level.\\
\quad Round each split part separately from its original.\\
\quad Unite representatives and prune channel dictionaries.
\end{quote}

\smallhead{Implementation without the original rows.}
Reduce the representative lists as in Section 3. Scale all totals and dictionary entries proportionally when taking portions, then add and cancel as in Section 4, with capacity $J$. Fix a channel. Write $c_R$ for the stored count of key $R$, zero if absent, $f_R$ for its exact count on the conceptual rows, and $C=\sum_R c_R$. Use the usual counter deficit~\cite[Theorem 1]{merge}. In exact arithmetic,
\begin{equation}\label{e:slack}
 0\le f_R-c_R\le \frac{P w(G)-C}{J+1}.
\end{equation}
Initially the counts are exact before any pruning, with $C\le Pw(G)$. Both sides scale linearly and add under union. A cancellation of amount $z$ raises the right side by $z$ and the left side by at most $z$. This also proves the bound when canceling a singleton's entries.

Use zero for an invisible block. By inclusion-exclusion a visible block makes at most $A$ point errors. By \eqref{e:balance} the sum of the weights of all visible blocks is at most $2^{B-1} W_F$, where $W_F$ is the total true surviving mass. Conceptual pieces still sum to the original data. Thus the error in each unnormalized channel is at most
\[
 \frac{AP\,2^{B-1}}{J+1} W_F \le \frac{\eps}{6}W_F.
\]
This leaves room for rounding. Exact emptiness follows from the representatives alone.

\subsection{Bit cost even on highly unbalanced trees}

The preceding proportional splits can generate large rational denominators. Assume now $1\le w_i\le W$ are integers and the shifted values have $b$ fractional bits. All block weights remain positive integers because a split transfers exactly the smaller of two integer masses. Keep these weights exact. At a node with $t$ leaves use the largest dyadic power $\eta_t$ no greater than
\[
 \min\left\{2^{-b},\,
  \frac{\eps}{1000(A+1)2^B B^2t^2}\right\}.
\]
The grid can be selected using a dyadic lower estimate for $\eps$ within a factor two. We store the leaf count once per state. Child grids align with the finer parent grid. On each split, calculate each scaled dictionary count and each shifted total separately for both portions and round down to this grid. Remove zeros. Representatives are still those of the positive conceptual portions, even if a numeric channel vanishes. Additions, weight comparisons and cancellations remain exact on the grid. Rational products and divisions with a final floor need only a constant multiple of the stored bit size in temporary arithmetic.

To verify this rounding rule, allow an extra term $a_G w(G)$ on the right of \eqref{e:slack}. Also bound the absolute error of each shifted total by $a_G w(G)$. Start with $a_G=0$. Scaling preserves the coefficient. Addition takes at most the larger coefficient by convexity. Cancellation obeys the same accounting as before. Rounding down decreases $C$, so the original budget on the right cannot decrease. The extra error in any one entry or shifted total is at most $\eta_t$. Since every nonempty portion has weight at least one, increasing its coefficient by $\eta_t$ suffices. The coefficient is only for the analysis.

At most $2B^2$ collisions occur at any node and leaf counts increase strictly along each path to the root. The largest final coefficient is therefore at most
\[
 2B^2\sum_{t\ge1}\eta_t
 \le \frac{\eps}{250(A+1)2^B}.
\]
There are at most $A+1$ affected terms per visible block and channel, including its total. Using \eqref{e:balance} again leaves the combined channel error below $\eps W_F/5$. Do not floor a visible block estimate at one. Its true surviving mass can be fractional. The mixture decoder of Section 6 proves the soft-query bound. Stored counts are at most $tW$, with $O_{p,q}(b+\log(2t/\eps))$ fractional bits. This proves Theorem~\ref{t:tree}.

\subsection{From additive error to surviving-mass error}\label{s:general}

For an arbitrary finite family of tests, call the set of tests seeing an item its signature. The signature of a weighted block is the union of signatures of its positive rows. Assume no row is invisible to every test, or discard such rows. Suppose strictly increasing chains of nonempty union signatures have length at most $b$. Equivalently there are at most $b$ ordered pairs of items and tests with each item visible to its own test and invisible to all later tests. To see this, take one newly visible test and one item witnessing it at each enlargement. Conversely the pairs force strict enlargement of successive unions.

\begin{theorem}[General conversion]\label{t:general}
Assume an exact signature representation of size $V$ supporting union and visibility, and a deterministic additive state of size $S(\eta)$ for nonnegative channels bounded by row weight, including mass. On any block of weight $w$ it approximates every tested channel within $\eta w$ after arbitrary allowed merges. A singleton can be scored exactly on arrival. Let $0<\delta\le1/5$.
\begin{enumerate}
\item With access to the minimum estimated mass of a test seeing a given block, $2b$ blocks of size $V+S(\delta/(12b))$ plus their scales and weights suffice in insertion order.
\item With signature containment tests and additive states preserving their bound under arbitrary proportional splitting and recombination, $b$ blocks of size $V+S(2^{1-b}\delta)$ plus levels and weights suffice on every binary tree.
\end{enumerate}
Both conclusions give absolute error at most $\delta W_F$ in every channel and exact detection of zero surviving mass. They apply at every intermediate state and under adaptive choices of inputs and tests.
\end{theorem}

\begin{proof}
For the first part use the snapshot and destination rule of Section 4, setting an invisible block's contribution to zero. In Lemma~\ref{l:time} the only combinatorial step is the ordered-pairs bound, now with $b$. The proof of the modulo-two bound uses the same property with the order reversed. At a fixed prefix each occupied level $l$ has total weight at most $4b2^l/(1-\delta)$ by the starting-weight bound. If visible, $2^l\le(1+\delta)W_F$. Summing the geometric series gives total visible weight at most $12bW_F$. Therefore the additive guarantee closes the snapshot induction. An oracle for arbitrary additive error only on the original static input would not suffice.

For the second part run the three signature rules of Section~\ref{s:merge}. Their proofs use only union, inclusion, positive portions and chain length. At every completed node the sum of visible block weights is at most $2^{b-1}W_F$. Applying the promised additive guarantee proves the claim. Bit costs require a stable implementation of scaling such as the grid proof above. If each read combines at most $a$ independently estimated counts with coefficients bounded by one, use accuracy $\eta/a$ per count to implement the assumed channel bound.
\end{proof}

For hyperedges of at most $p$ vertices, deleting up to $q$ vertices retains exactly the edges disjoint from the mask. The same construction estimates a weighted edge-attribute mean, including when only one edge remains. Excluding categories in an aggregate database query is another application. Chain length alone gives neither the required additive state nor efficient minimization.

\smallhead{A limitation of predetermined pairwise mixing.}
For a precise restricted converse, fix a complete binary tree of height $B-1$, and at each internal node prescribe positive convex coefficients before seeing the support labels. Each node represents one mixture of its children, with no auxiliary copy in this model. There is a labeling for which the two equal-height child subtrees have incomparable signatures at every internal node and some visible root mask sees at most $2^{1-B}$ of its weight.

Indeed take the $B$ distinct $p$-sets on $p+q$ tags. Each has a private test given by its complement. A subtree with $j$ levels (a singleton has one) can realize any list of $j$ distinct types, one prescribed type having weight at most $2^{1-j}$. For the induction put that type only in the child with smaller coefficient, and a different type only in the other child, sharing the remaining $j-2$ types. Apply induction to the smaller child and realize the other child by the same construction with any target. Private tests certify incomparability and strict growth. Multiplication by at most one half proves the claim.

This is an upper bound on the minimum visible fraction that such a rule can guarantee. It does not imply an exponential lower bound on bits or cover algorithms choosing coefficients after inspecting the signatures. Indeed the common-tag construction avoids this loss. Conversely a method storing only a single common core per block and requiring positive survival whenever a mask misses that core can need $q^p$ blocks. Take every transversal of $p$ disjoint groups of $q$ tags. A block mixing different transversals differs on at least one group. Its common core misses that group, yet excluding the whole group kills the block. The unrestricted question of polynomial dependence on $B$ at inverse-first-power accuracy remains open.

\smallhead{An offline comparison.}
With access to the rows, select at most $B$ supports witnessing the entire current signature and take the minimum selected mass from each. Each visible test sees at least a $1/B$ fraction of this group. While the signature stays the same, unite all such groups. Each step exhausts at least one row. Each strict signature drop starts a new group, hence there are at most $B$ final blocks. These operations require access to the residual rows after taking portions, which the online dictionaries do not provide.

\subsection{Merging by common tags}\label{s:coremerge}

The factor $2^B$ in Theorem~\ref{t:tree} comes from halving a visible fraction at each possible signature level. We can use the structure of the tag sets directly. Each block will store just one set of common tags, called its core. A mask missing this core always leaves at least half the block's weight.

\begin{theorem}[Common tags]\label{t:coremerge}
Under the hypotheses of Theorem~\ref{t:tree}, set
\[
 N=1+\sum_{r=1}^p\left(\left\lceil\frac{(2pq)^r}{r!}\right\rceil-1\right),
 \qquad J_0=\left\lceil\frac{12 AP}{\eps}\right\rceil.
\]
There is a deterministic summary with the same accuracy and bit guarantees on every binary merge tree, with at most $N$ blocks. A block stores one core of size at most $p$, a mass and $D+1$ totals and dictionaries of capacity $J_0$ each.
In particular $N\le2(2eq)^p$.
\end{theorem}
\begin{proof}
For a block $G$ with core $C$ of size $r$, require all its supports to contain $C$. Require every tag outside $C$ to occur in at most $(p-r)/(2pq)$ of the block's mass. A singleton uses its full support. Unite blocks with identical cores. These operations and proportional splitting preserve both requirements. By the union bound, any mask of size at most $q$ avoiding $C$ leaves at least half the mass. A mask meeting $C$ leaves zero.

After combining two states, first unite identical cores. Process sizes $r=p,p-1,\ldots,1$ in this order. Suppose at least $(2pq)^r/r!$ distinct cores have size $r$. In this family find a subfamily and a common subset $C'$ of size $d<r$ such that each tag outside $C'$ occurs in at most $(r-d)/(2pq)$ of the subfamily's cores, counting each core once. Start with $C'=\varnothing$ and the full family. If the condition fails, add a violating tag to $C'$ and restrict to cores containing that tag. After $r$ restrictions the surviving number would strictly exceed
\[
 \frac{(2pq)^r}{r!}\prod_{i=0}^{r-1}\frac{r-i}{2pq}=1,
\]
impossible for distinct size-$r$ cores all containing the same $r$ tags. Thus the procedure stops sooner. Fix all ties deterministically.

Take the smallest mass in this subfamily. Remove that much from each member by scaling every conceptual row proportionally. Unite all the equal portions at core $C'$, leaving any positive excess at its old core. For an outside tag, the portions whose old cores contain it account for at most $(r-d)/(2pq)$ of the union's mass. In the other portions the old frequency bound applies. The resulting fraction is at most
\[
 \frac{r-d}{2pq}+\frac{p-r}{2pq}=\frac{p-d}{2pq}.
\]
Combine identical cores and repeat until the size-$r$ count is below the threshold. Each step eliminates at least one old core and creates at most one strictly smaller core. The potential $\sum_C(1+|C|)$ starts at most $H=2(p+1)N$ and drops by at least one. There is at most one empty core. This proves the block bound. In the sum of $(2pq)^r/r!$ for $0\le r\le p$ each term is at least twice its predecessor. Use $p!\ge(p/e)^p$ for the last estimate.

Retain the full subset counters of Section 4, even for tags in the core. Apply the scaling and cancellation rule from Theorem~\ref{t:tree} with capacity $J_0$. The counter deficit~\eqref{e:slack} holds for each portion and for any sequence of additions used to form their union. Only completed blocks need to satisfy the core conditions. The sum of masses of visible blocks is at most $2W_F$. The channel error before rounding is therefore at most $2APW_F/(J_0+1)\le\eps W_F/6$.

For integer input weights, transferred masses, remainders and unions still have integer masses. At a node of $t$ leaves use the largest dyadic grid spacing at most
\[
 \min\left\{2^{-b},\ \frac{\eps}{1000(A+1)Ht^2}\right\}.
\]
Use separate downward rounding for both portions from the original block. Along any dependency path at most $H$ splits occur at this node. The coefficient argument of Theorem~\ref{t:tree} gives a final rounding coefficient below $\eps/(500(A+1))$. Rounding thus adds less than $\eps W_F/250$ in each channel and the bit bounds are unchanged for fixed $p,q$. Exact visibility and the same mixture decoder finish the proof.
\end{proof}

For $p=q=3$ at $\eps=1/4$, this allocates at most $1{,}150$ blocks with $2{,}352$ entries per channel in each, or $2{,}704{,}800$ entries per channel overall. Theorem~\ref{t:tree} allocates $20$ blocks with $616{,}562{,}688$ entries per channel in each. These are sufficient capacities. Both can be far larger than practical budgets. The common-tag rule can also require scanning many candidate cores during a merge.

\smallhead{A sharper threshold.}
The following refinement also gives half survival. Put $x=2^{-1/p}$ and require a mask avoiding a size-$j$ core to retain at least $x^{p-j}$ of that block. Use the overflow threshold $\prod_{i=1}^j q/(1-x^i)$ at size $j$. In the restriction argument, after fixing $d$ tags, restrict on any further tag occurring in more than $(1-x^{j-d})/q$ of the current cores. The product again forces termination before $j$. A mask missing the new core misses at least $x^{j-d}$ of the selected old cores by the union bound. Equal portions therefore give survival at least $x^{j-d} x^{p-j}=x^{p-d}$. The potential and rounding arguments apply with the new block cap. For $p=q=3$ the allowed counts at sizes one through three are $14,117,707$, for a total of 839 including the empty core. Our timings use the original thresholds.

\smallhead{Soft reads without enumerating masks.}
Let $T_c$ be the stored block total in channel $c$. For the product query~\eqref{e:attention}, the block contributes
\[
 \left(\prod_{j\in Q\cap C}a_j\right)
 \left(T_c+
 \sum_{\substack{\varnothing\ne R\subseteq Q\setminus C\\ R\text{ stored}}}
   \widehat C_c(R)\prod_{j\in R}(a_j-1)\right).
\]
Indeed the first factor is the probability that the hypothetical mask avoids the core. On this event only tags outside the core can appear in~\eqref{e:incl}. Their exclusions remain independent, giving the second factor. If the first factor vanishes the contribution is zero. This is exactly the expectation of the stored hard reads including rounding and pruning. It can be evaluated by scanning the retained keys and testing each of their tags against a sorted query. No $2^q$ enumeration is needed.

\subsection{Continuously valued keys at bounded query scale}\label{s:continuous}

Now each key $z_i$ has at most $p$ nonzero coordinates in $[0,1]$. A nonnegative vector $\lambda$ has at most $q$ nonzeros, bounded by $\Lambda$. Replace the product in \eqref{e:attention} by $\exp(-\langle\lambda,z_i\rangle)$. Naive quantization to step $O(\eps/(p\Lambda))$ controls weight distortion but introduces inverse accuracy into the alphabet. The following construction separates the scale of the logits from the requested accuracy.

\begin{theorem}[Continuous inhibition]\label{t:cont}
Put $m=\max(1,\lceil\Lambda\rceil)$. A deterministic summary for arbitrary binary merges uses $O_{p,q}(m^{2p}D/\eps)$ numerical counters. For a sequential stream the bound can be reduced to $O_{p,q}(m^{\min(2p,3q)}D/\eps)$ counters. Both bounds give the accuracy of Theorem~\ref{th:main}. They allow exact initial comparisons and exact read arithmetic. The logit bound is public.
\end{theorem}
\begin{proof}
At each positive coordinate $a$ write $m z_{ia}=j_{ia}+t_{ia}$ with integer part $j_{ia}$ and $0\le t_{ia}<1$. Zero coordinates use zero for both parts. Write $\theta_a=\lambda_a/m\le1$. Treat the integer parts as coarse tags. In the first encoding use one tag $(a,j_{ia})$ when $j_{ia}>0$. For each queried coordinate draw a threshold $J_a$ with $\Pr(J_a>j)=e^{-\theta_a j}$ for $j=0,\ldots,m$ and put any remaining probability at $m+1$. Exclude all ranks $j\ge J_a$ for that coordinate. The resulting hard mask has size at most $qm$. Independent thresholds give exactly the coarse exponential factor in expectation. In the second encoding supply all tags $(a,j)$ with $1\le j\le j_{ia}$, excluding just the threshold tag when $J_a\le m$. The sparsities in the two encodings are $(p,qm)$ and $(pm,q)$ respectively.

Fix a realized hard mask $F$. Let $W_F$ be its surviving prior mass. We need the residual weights $\exp(-\langle\theta,t_i\rangle)$ on this subset. They lie in $[e^{-p},1]$. For either encoding let $P_+=P+1$ and $A_+=A+1$ at its new sparsities. In every shifted channel store a single frequent-item dictionary on pairs $(R,\nu)$. For each subset $R$ of a row's coarse support of size at most the new mask limit, including the empty set, and each nonnegative multi-index $\nu$ supported on its original positive coordinates, the per-unit contribution is
\[
         u_{ic}\, 2^{-|\nu|} t_i^\nu .
\]
The total per row is at most $P_+2^p$ per unit weight. For $R\subseteq F$ and $\nu$ supported on the original query coordinates, read the count with coefficient
\[
       (-1)^{|R|}\prod_{a:\nu_a>0}\frac{(-2\theta_a)^{\nu_a}}{\nu_a!}.
\]
The sum of absolute coefficients is at most $A_+e^{2q}$. The exact sum is the desired surviving residual channel by inclusion--exclusion and the exponential series. Entirely invisible blocks return zero. This construction also works for keys having no positive coarse rank.

For a concrete finite dictionary, put $\eta=\eps e^{-p}/5$ and choose a dyadic $h$ no greater than $\eta/(8 A_+e^{2q} C_0)$ and within a factor two of this threshold. Here $C_0=2$ for the half-survival construction of Section~\ref{s:coremerge} and $C_0=12B$ for exact sequential scale selection. Round every per-unit contribution down to the grid $h$ before weighting. Degrees greater than $\log_2(1/h)$ round to zero. Use capacity
\[
     J=\left\lceil 8 C_0 P_+ 2^p A_+e^{2q}/\eta\right\rceil .
\]
Power-series storage requires no real-valued keys. As in \eqref{e:slack}, the rounding at the leaves costs at most $h$ per unit per coordinate and cancellation costs at most $P_+2^p/(J+1)$. The sum of visible block masses is at most $C_0 W_F$. For sequential scales use the separate ordinary coarse mass channel of Section 5. Its witness bounds give this same inequality by summing the weights ever visiting visible levels. For arbitrary merges use the proportional split routine of Section~\ref{s:coremerge}. For integer weights, choose nested grids no coarser than $h/(10Ht^2)$ at a node with $t$ leaves, where $H$ is that section's operation bound. The additional per-unit rounding coefficient is at most $h$ by summing along a path. Thus the total error is at most
\[
  C_0 W_F A_+e^{2q}\left(2h+P_+2^p/(J+1)\right)\le \eta W_F.
\]
Average before dividing. Since each residual mass is at least $e^{-p}W_F$, this gives channel error at most $\eps/5$ times the true mass. The earlier ratio calculation applies.

For the first encoding the number of blocks and $A_+$ are both $O_{p,q}(m^p)$, while $P_+$ is bounded at fixed $p$. For the second, $B,P_+=O_{p,q}(m^q)$ and $A_+$ is bounded. The exact sequential construction has $2B$ blocks and a separate coarse dictionary of capacity $64BPA$. Applying the better bound yields the statement. Counters on integer streams take $O_{p,q}(\log(2mtW/\eps))$ bits apart from indices. Each key needs a bounded number of original tag and rank indices and exponents at most $\log_2(1/h)$. The bounds concern stored state. Computing all contributions and averaging over thresholds may be expensive.
\end{proof}

The continuous lower example of Section~\ref{s:break} uses growing query scale. These results separate fixed scale from very large scale. They do not identify the optimal dependence on $\Lambda$.

\section{Where the guarantee breaks}\label{s:break}

\smallhead{A single unrestricted positive bonus.}
Give each of $t$ unit-weight items a different singleton tag and an independent sign value. Allow a query to multiply one weight by $4t$. The resulting signed mean has the selected sign and magnitude at least $(4t-(t-1))/(4t+t-1)>3/5$. Thus accuracy $1/2$ reveals each bit. An unrestricted inhibitory query in the binary model cannot implement this type of selection at constant sparsities.

\smallhead{Two continuous coordinates.}
Support sparsity alone is insufficient even with nonpositive queries. For $s_i=i/(t+1)$ use unit weights, sign values and keys
\[
 k_i=(s_i^2,(1-s_i)^2),\qquad
 z_j=-4(t+1)^2(1-s_j,s_j).
\]
The logit $z_j^\top k_i$ differs from its maximum by $-4(i-j)^2$. Other relative weights sum to at most $2\sum_{r\ge1}e^{-4r^2}<0.04$, again revealing the sign with accuracy $1/2$. The entries are rational with $O(\log t)$ bits. The query scale grows with length. This example excludes a bound independent of the number of available amplitude levels at fixed word precision scaling. It does not exclude approximation for a bounded query norm.

In both examples a deterministic state must distinguish all $2^t$ sign choices. Even for randomized success at least $2/3$ per fixed query, uniform independent signs require at least $t(1-H_2(1/3))$ bits. Indeed, conditioned on the state and public randomness, each bit has conditional entropy at most $H_2(1/3)$ by the binary prediction error bound. Sum over bits and use independence. Here $H_2$ denotes binary entropy in bits.

\smallhead{Singleton keys already admit a simpler solution.}
For $p=1$ and arbitrary $q$, use a weighted frequency summary on singleton tags in each channel, plus exact totals including untagged rows. The tail bound of Berinde et al.\ \cite{tail} and its weighted version \cite[Theorem 2]{med} give point error at most $T_q/(k^\ast-q)$ with $2k^\ast$ counters, where $T_q$ is the channel mass outside the $q$ heaviest tags. For any mask $F$, $T_q\le W_F$. Subtracting at most $q$ estimates costs at most $qW_F/(k^\ast-q)$, zero if $W_F=0$. Take $k^\ast\ge q(1+5/\eps)$ and apply the same soft decoder. With overlapping supports, excluded rows may contribute substantial mass to many other tags.

\smallhead{One exclusion via SpaceSaving.}
With $m>p$ slots, run weighted SpaceSaving~\cite{ss} on the tags. \emph{Update all tags resident at the start of each row before admitting missing tags.} On a miss, use an empty slot or replace a minimum upper counter, adding the new weight to its old estimate. Keep exact overall totals. For the queried tag subtract only the mass and shifted totals recorded since its last admission, or zero if absent.

Upper counters dominate resident frequencies. An absent frequency is at most the minimum upper counter (zero until full), by induction since this minimum never decreases. Consider the prefix just before the queried tag's latest admission row, or the current prefix if absent. The tag was absent at this boundary by the update order. For prefix mass $W$, total upper counts are at most $pW$. Hence missed tag mass $b\le pW/m$. Since $W_F\ge W-b$, we get $b\le pW_F/(m-p)$. Missed shifted mass is no larger. Thus $m\ge p(1+5/\eps)$ suffices by the same ratio bound. A second exclusion could remove almost all of $W-b$.

\section{Matched measurements on synthetic streams}

We compare bounded states with the same persistent data budgets and the same observed rows. All values are signs. The learner sees no evaluation mask during an update. We treat a wrong \emptyflag{} decision as error two. These are absolute errors on normalized reads. Neither latency nor the memory footprint of a Python process is measured.

For these integer streams, every counter method floors the denominator of a nonempty block at one before summing blocks or selecting levels. This projection cannot increase the absolute error on that block. The proof sums absolute bounds over blocks, so the same guarantee holds. We clip normalized predictions to $[-1,1]$.

\smallhead{Conditional sampling control.}
For each repetition assign an independent exponential priority of rate $w_i$ to each incoming row. For a fixed mask, the surviving minimum selects each item in proportion to its weight. This follows by integrating its exponential density against the probability every other surviving priority exceeds it. Sort by priority and apply the representative scan in Section 3. Whenever a row is the first survivor of a mask, the scan keeps it. Thus at most $B$ records suffice to preserve the sampled winner for every mask. Insertions only require merging the retained list with the new item and repeating the scan. This uses weighted representative families and coordinated sampling \cite{rep,cohen}. Averaging repetitions estimates an ordinary conditional mean even when a global reservoir would miss a rare event. It gives no deterministic uniform guarantee.

\smallhead{Two exclusions.}
Each stream has 1,536 rows. A row has a recurring tag and a fresh private tag. Relabel all tags uniformly. Probe the same two recurring tags, called 0 and 1, after every insertion. Every 128th row also test all 37 subsets of at most two of the eight recurring tags. Use four independent seeds per condition, 552101--552104.

In the broad condition the recurring tag is uniform on eight tags. Otherwise tag 0 is the default, every 17th row uses tag 1 and every 221st row uses tag 2 with precedence. The equal condition and broad control have unit weights. The rare and biased conditions assign $2^{30},2^{15},1$ to the three respective classes. At the last prefix only six rows survive the designated exclusion, carrying less than $4\times10^{-12}$ of total mass. Signs are independent and fair except in the biased condition, where the surviving signs are negative and all others positive.

\smallhead{Allocation.}
Each method gets 5,904 bytes. We reserve 18 blocks, each with a 72-byte header including representatives and two dictionaries of eight records apiece. Records hold a pair of 32-bit tag IDs and a 64-bit integer. The pooled control uses one such header and two larger dictionaries of 182 counters each without scale separation. SpaceSaving gets 182 entries, each with a pair ID, upper count and two counts since admission. It uses the same inclusion-exclusion and emptiness test. The conditional sampler gets 57 repetitions, six records of two IDs, a binary64 priority and one sign byte per repetition. We count allocated payloads, excluding temporary arithmetic, testing data, container overhead and an external random source. Reserved space includes unused slots. The tested $K=8$ is far below the sufficient theorem bound.

\section{Results and controls}

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Two exclusions & Levels & Pooled & SpaceSaving & Conditional sampling\\
\midrule
Broad   & .02325 & .00349 & .00000 & .12385\\
Equal   & .00000 & .29452 & .00000 & .05909\\
Rare    & .00000 & .34717 & .39480 & .05909\\
Biased  & .00000 & 1.71354 & 1.71354 & .00000\\
\bottomrule
\end{tabular}
\aside{Mean absolute error on the designated query, averaged over all 1,536 prefixes and four seeds. The sampling estimate in the biased case is exact because all survivors have the same sign.}
\end{center}

The level method was exact on every scheduled read in the last three conditions. At most three of the eighteen reserved blocks were active. On the broad control its worst designated error reached 0.60, while SpaceSaving was exact on every designated read. The worst error on scheduled sweeps for the latter was 0.06984 in the equal condition and 1.33333 in the rare one. These measurements do not imply that reducing $K$ is uniformly safe.

\smallhead{One exclusion.}
A separate test used 3,072 rows and eight seeds, 352309--352316. Each row again combined a recurring tag and a private tag. In the broad control the recurring tag was uniform on 256 tags. In the burst and random-sign conditions the dominant tag had weight $2^{28}$ and every 31st row was a unit-weight exception with a different recurring tag. Burst signs were negative on exceptions and positive elsewhere. In the switch condition the dominant tag changed every 1,024 rows and its weight rose from 1 to $2^{16}$ to $2^{32}$, with the exception schedule restarting. Except in the burst condition the signs were independent and fair. The probe excluded the current dominant tag, or a fixed tag in the broad control.

\begin{center}\footnotesize
\begin{tabular}{@{}llrrrrr@{}}
\toprule
Bytes & Stream & Levels & Pooled & By position & SpaceSaving & Sampling\\
\midrule
2,016 & Broad & .00141 & .00132 & .00133 & .00127 & .08541\\
& Burst & 0 & 1.94596 & 1.95605 & 0 & 0\\
& Random signs & 0 & .15149 & .16962 & 0 & .08737\\
& Switch & 0 & .14336 & .15066 & 0 & .08331\\
\midrule
7,200 & Broad & .00139 & .00092 & .00095 & .00087 & .06297\\
& Burst & 0 & 1.80078 & 1.85856 & 0 & 0\\
& Random signs & 0 & .22106 & .20417 & 0 & .05482\\
& Switch & 0 & .24161 & .24350 & 0 & .05296\\
\bottomrule
\end{tabular}
\aside{Mean absolute error over every prefix on the designated query. The position control counts the smaller and larger tag separately. SpaceSaving was added after the other one-tag measurements, then included in the two-tag plan before running it.}
\end{center}

One exclusion is a useful negative control. The direct SpaceSaving rule matches the proposed method on all three concentrated probes and has lower mean error on the broad control. This limits the empirical case for using multiple levels to harder query families.

\section{Reproduction and limits}

\smallhead{One-tag allocation.}
The common tags of a block determine exactly which singleton exclusions empty it. Store their intersection in place of the representatives. The original experiments reserved nine blocks of $32+24K$ bytes at $K=8,32$. The 32-byte header covers two totals, the common tags, sizes, level and padding. Each entry costs 12 bytes. The pooled and position controls use a single header, splitting remaining space into two or four equally sized dictionaries. SpaceSaving uses 28 bytes per tag after its header. In each conditional race retain the winner and the best item avoiding each of its two tags. Only the winner needs tag IDs. This takes 35 bytes per race for three priorities, three signs and two IDs. The sampler gets 57 or 205 repetitions.

\smallhead{Checks.}
An earlier exhaustive test at $\eps=1/4$ used the full analytical capacity, $K=512$ for $p=q=1$ and $13{,}824$ for $p=q=2$. It checked 3,153,900 prefix-mask combinations with no false emptiness decisions. The worst hard output errors were 0.001305 and zero respectively. The two-tag run used only 44 counters in its fullest dictionary and never cancelled. Repeating that setting with $K=12$ gave 944 cancellations and worst error 0.75. In a preliminary implementation large opposing terms lost precision in binary64. The recorded hard sums and counters use integer arithmetic. Inputs on a grid can still demand additional bits for intermediate sums.

\smallhead{Reproduction.}
In the original evidence archive, use the synthetic experiment directory identified in the accompanying README. Run \textit{stress.py}, \textit{matched.py}, \textit{two.py}, \textit{verify.py} and \textit{verifytwo.py} using Python and NumPy. The three plans distinguish initial tests from subsequent controls. Independent calculations checked 7,232 conditional reads against the underlying one-tag races and 53,760 two-tag witness and race cases. These initial tests use generated streams. The amount of working memory, fixed allocations for larger sparsities and time to select scales are obstacles to deployment. Learning sparse inhibitory keys without compromising task quality remains open.

\section{Numerical checks of arbitrary merges}

\smallhead{Nine tags.}
We used integer arithmetic with $p=q=2$, binary supports, sign values and $\eps=1/4$. For each of three conditions and two seeds, combine 96 rows in four different orders. We tested a left fold, a balanced tree, randomized pairing and repeatedly combining the two lightest states. At each of 95 internal nodes, check all 46 masks. Conditions comprise a broad distribution on pairs, a rare complement with two frequent centers and highly unequal weights, and a version with signs determined by rarity. An audit outside the algorithm tracks the conceptual fractional rows using exact rational arithmetic.

\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$J$& Cancellations & Inexact floors & Mass error & Output error\\
\midrule
6 &5,569&4,014&14&2\\
16&2,018&7,992&2.888&1.053\\
6,912&0&8,038&$1.56\cdot10^{-10}$&$2.76\cdot10^{-10}$\\
\bottomrule
\end{tabular}
\end{center}
\noindent
Errors are maxima over 104,880 checks per capacity, relative for the mass and absolute for the output. The mass error is measured before any clipping. The test floors only the final nonempty integer-stream denominator at one and clips the shifted mean. All emptiness decisions agreed. The run reached six occupied levels and minimum visible fraction $1/32$. At the sufficient capacity the largest dictionary held only 44 entries, so the accuracy check exercised splitting and rounding but no pruning.

\smallhead{Forcing cancellations.}
After this diagnostic we kept $J=6{,}912$ and constructed three stars of 8,192 edges each. Each item has a center tag and a globally unique leaf tag. The three per-row weights are $2^{30}+3$, $2^{15}+1$ and $1$. Excluding the first two centers retains a fraction below $10^{-9}$. We used two seeds and two sign laws, fair and center-dependent. We merged adjacent pairs within each star and tested all three choices of the first two stars to combine. Four edges of one star give a level-three block visible exactly when the center is allowed, permitting a direct implementation of the signature test.

Each of twelve trees received 108,311 root queries covering every allowed center mask, every leaf alone and with each center, and ten thousand random leaf pairs. The largest relative mass error was $1/1024$. The largest output error was below $0.001517$, with the largest value attained on the rare mask. Each run had 10 to 12 cancellations and no inexact floors. Together the two diagnostics exercise both error sources. They do not demonstrate a time or byte advantage over exact storage.

\section{Search cost, adaptive reads and one million ratings}

\smallhead{Scale decisions.}
We timed the two searches on identical snapshots, alternating their order. Each stream has 256 two-tag rows, 24 possible tags and $q=2$. We used five seeds per condition. On the concentrated streams, most supports include tag zero and a row containing tag one weighs $2^{16}$. The broad streams use uniform distinct tags and unit weights. At 2,560 insertions all visited minima were between the exhaustive minimum and $1.20$ times that minimum, up to rounding. These trials have no coarse pruning. Exact inclusion--exclusion then makes the separate invisible-child correction unnecessary.

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
&\multicolumn{2}{c}{Median masks evaluated}&\multicolumn{2}{c}{Median microseconds}\\
Stream&Branch&Exhaustive&Branch&Exhaustive\\
\midrule
Broad &146.5&301&1,103&1,696\\
Concentrated&21&301&278&3,364\\
\bottomrule
\end{tabular}
\end{center}
\noindent The branch implementation also tests a median 277 and 106 marginal drops respectively using aggregate scans. Reaching the same mask through two paths counts twice. The exhaustive comparator is a Python loop. Vectorization, data layout and pruning costs can change the comparison.

\smallhead{Dictionary and soft-read timings.}
We compared a C++17 two-tree implementation with a key tree that scans on overflow, on 1,024 source blocks of 192 weighted updates each, replaying each source into one resident dictionary. Keys are uniform over 8,192 integers and weights over 1 through 1,000 up to modular rounding. Across seven seeds at each of three capacities the resulting dictionaries were identical. The figure reports median elapsed time per input or replayed update, including source construction. It excludes scale choice. Separately we compared exact rational soft decoders on 160 two-tag rows, using 24 queries per size, eight at each common attenuation $2^{-1},2^{-4},2^{-12}$. All 72 read pairs agreed after evaluating the common-core implementation's decoder. The direct method was slower at $q=2$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \s/\limit/\labela in {0/4/Dictionary update (ns),6.45/5/Soft read ($\mu$s)}{
\begin{scope}[xshift=\s cm]
\node[anchor=west,font=\small\bfseries] at (0,3.25){\labela};
\foreach \yy in {0,1,2,3}{
 \draw[black!13] (.68,.15+.86*\yy)--(5.6,.15+.86*\yy);
}
\draw[gray] (.68,2.75)--(.68,.15)--(5.6,.15);
\end{scope}}
\foreach \y/\t in {0/10,1/100,2/1000,3/10000}
 {\node[anchor=east,font=\scriptsize] at (.66,.15+.86*\y){\t};}
\foreach \y/\t in {0/100,1/1000,2/10000,3/100000}
 {\node[anchor=east,font=\scriptsize] at (7.12,.15+.86*\y){\t};}
\foreach \x/\t in {1.15/32,3.14/256,5.15/2048,7.6/2,9.59/4,11.6/8}{
 \node[anchor=north] at (\x,.11){\t};}
\node at (3.15,-.57){Capacity};
\node at (9.6,-.57){Query size};
\draw[pine,very thick] plot[mark=*] coordinates{(1.15,1.429)(3.14,1.632)(5.15,1.573)};
\draw[clay,very thick] plot[mark=square*] coordinates{(1.15,1.860)(3.14,2.082)(5.15,2.493)};
\draw[pine,very thick] plot[mark=*] coordinates{(7.6,.667)(9.59,.754)(11.6,.883)};
\draw[clay,very thick] plot[mark=square*] coordinates{(7.6,.617)(9.59,1.378)(11.6,2.665)};
\node[pine,anchor=west] at (3.6,1.25){Two trees};
\node[clay,anchor=west] at (2.8,2.5){Scan};
\node[pine,anchor=west] at (9.55,.49){Direct};
\node[clay,anchor=west] at (8.2,2.19){Enumerate};
\end{tikzpicture}
\end{center}
\noindent Both vertical axes are logarithmic. At $q=8$ median times were $712$ versus $84{,}005$ microseconds in the Python implementations. All timings are local CPU diagnostics under shared load. They give no end-to-end throughput guarantee.

\smallhead{Adaptive choice of a read.}
A selector with access to the exact prefix and returned estimates tested every observed singleton exclusion at six checkpoints on each of 64 streams, then selected the worst query for one designated method. It had no access to the sampler's private state. The arrivals themselves were fixed. We used the four one-tag conditions above with 16 new seeds, 1,536 rows each. Each method had 1,344 payload bytes. Six reserved blocks at $K=8$ compete with the pooled allocation of Section 5 and 38 independent conditional races. As in the earlier controls, capacities are below the sufficient bound. We measured mean absolute value error over 384 prefix selections per rule.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Selection rule&Fixed levels&Pooled levels&Conditional races\\
\midrule
Uniform observed tag&.001179&.001167&.097333\\
Largest race error&.001206&.001202&.154336\\
Largest fixed error&.003235&.002768&.098745\\
Largest pooled error&.003001&.003296&.097764\\
\bottomrule
\end{tabular}
\end{center}
\noindent The direction reverses in the last two rows. Paired pooled-minus-fixed differences, using the 16 seeds as blocks, were $-.000468$ and $+.000295$ with standard errors $.000059$ and $.000037$. This response-adaptive comparison does not establish a universal separation from sampling.

\smallhead{A large stream with no rare slice.}
We used all 1,000,209 MovieLens 1M ratings \cite{movie} in timestamp order with file-order ties. Each row has unit weight, a user tag, a movie tag and value $(\mathrm{rating}-3)/2$. We exhaustively tested 49,925,028 final singleton and pair exclusions over the 9,992 ID slots, including unused slots. Each user--movie pair occurs at most once. As a strong control we stored only the count and sum of rating minus one for each tag. These fit in unsigned 16-bit fields on these data. Ignoring pair intersections loses at most one row. The 40,000-byte payload includes a 32-byte header. A simple control exploits the geometry of this dataset.

We test the one-block cancellation dictionaries, without level selection or visibility correction, as a broad-support ablation. Two channels each have capacity 510 or 4,094 with 8-byte key and count entries plus a shared 32-byte header. At 8 KiB a uniform sample stores 2,040 packed events of four bytes each and the same exact global totals. Estimate excluded counts and sums by inverse sampling fraction, then subtract. We drew each sample uniformly without replacement at the known final horizon. The unconditional baseline ignores exclusions.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Final query method&Max value error&Max relative mass error&Mean value error\\
\midrule
Unconditional&.002582&.006460&.0000657\\
One block, 8 KiB&.002581&.006460&.0000649\\
One block, 64 KiB&.000808&.001246&.0000362\\
Uniform, 8 KiB, three seeds&.003199--.003702&.004957--.005706&.0001450--.0001508\\
Dense marginals&.00000130&.00000101&$9.37\,10^{-9}$\\
\bottomrule
\end{tabular}
\end{center}
\noindent On a second task, map each raw ID modulo 128 in separate namespaces. Across all 2,763,520 triples of the resulting 256 tags, exact singleton marginals alone give worst value error $.00006383$. Adding bounded intersection dictionaries at 8 KiB does not improve that maximum. The unconditional control gives $.004936$ and the three uniform controls give $.008698$ to $.009543$. The point of these tests is to measure the simpler alternatives. A frequent-item summary has little room to improve them in this regime. Neither table is a test of the full sufficient-capacity theorem on a deployed language model.

\smallhead{A six-bit control for the mean alone.}
Let $\bar v$ be the global mean on $n$ events. For each tag store an approximate sum of $v_i-c$ over the events carrying that tag. Estimate the answer by subtracting the queried sums divided by $n$ from $\bar v$, clipping to $[-1,1]$. With no intersection or rounding errors the deviation before clipping is exactly $m|c-y|/n$, where $m$ events are removed and $y$ is the surviving mean. This follows by substituting $n\bar v=(n-m)y+\sum_{\rm removed}v_i$. So even exact sums can fail badly for small surviving sets. This control omits the mass estimate.

Use the 63 signed levels of magnitude $\operatorname{round}(4(1.25^i-1))/4$ for $i=0,\ldots,31$, with one zero. After each update, round randomly to neighboring levels with linear interpolation probabilities \cite{stoch}, clamping past either end. The packed state uses 7,526 bytes including the header, with an external random source. We added this comparison after inspecting the ratings totals. Across three seeds on the same exhaustive query list, maximum value errors were $.001641$--$.001963$ for $c=0$ and $.001192$--$.001326$ for $c=1/4$. The latter choice gave mean errors $.00002802$--$.00002876$. Between 6,773 and 12,438 individual updates hit the range limit in those centered runs. Saturation introduces bias. The small errors here depend on the distribution and task.

\smallhead{An earlier negative control.}
The original trained prediction task used a 907-image stream. A table retaining the first twenty tags answered every designated query exactly. The level method's mean absolute deviation on the primary condition was 9.89 percentage points. Even the observed support pairs could have been stored within budget. The full comparison and the subsequent pooled follow-up are preserved in the evidence package.

\end{document}